\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,xcolor}
\usepackage[hmargin=1.08in,vmargin=0.96in]{geometry}
\usepackage{microtype,aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\usepackage[colorlinks=true,linkcolor=blue!50!black,urlcolor=blue!50!black,citecolor=blue!50!black]{hyperref}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\hypersetup{pdftitle={Order-two classes on the five-rung ladder},pdfauthor={Robert Barritz},pdfsubject={Preprint, Version 1},pdfkeywords={graph configuration spaces, integral homology, torsion, ladder graphs, cubical chains}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newcommand{\Z}{\mathbb Z}
\newcommand{\suppref}[1]{\textnormal{\hyperlink{support}{[Support, #1]}}}
\PaperTitle{Order-two classes on the five-rung ladder}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{13 November 2026}

\begin{document}
\PaperTitleBlock
\begin{abstract}
Let \(G\) be the five-rung ladder and let \(F_{12}(G)\) be the space of twelve
ordered distinct points on \(G\). We construct 924 degree-four integral
classes, indexed by ordered allocations of six labels to each end. The
kernel of the map from integer coefficient vectors to homology consists
exactly of the even vectors. The resulting subgroup is
\((\Z/2)^{924}\). The proof identifies the relevant relations in the full
incoming boundary and checks the local integral identities by finite
certificates.
\end{abstract}
\PaperAssuranceStatus{This preprint presents the result provisionally.
Lean checked the two closed homology statements. The finite calculations
concern six-label chains. The proof of their consequences for every
twelve-label coefficient vector also checks the full incoming boundary
and the comparison with singular homology. The checks use the standard
Lean axioms and the stated pinned libraries. Independent AI reviews examined the written argument and checked parts of
the formal proof. The full build was replayed by the project.
No qualified human mathematician has examined the proof.}

\section{Introduction}
Let \(G=P_5\square K_2\), with the two ends distinguished. For a finite label
set \(A\), write \(F_A(G)\subset G^A\) for the subspace of injections.
The case \(A=\{0,\ldots,11\}\) is denoted \(F_{12}(G)\). All homology is
singular homology with coefficients in \(\Z\), except when we explicitly
discuss a chain model.

Chettih and Lütgehetmann conjecture that the integral homology of
ordered graph configuration spaces is torsion-free \cite[Conjecture 3]{cl}.
Hainaut, Knudsen and Wawrykow state the same folklore conjecture
\cite[Conjecture 1.7]{hkw} and study asymptotics over fields.
Chettih and Lütgehetmann prove torsion-freeness for finite trees with
loops \cite{cl}. An constructs torsion of every finite order for
\emph{unordered} configurations \cite{an}. The fixed ordered
configuration space studied here is the one in Theorem \ref{thm:main},
which would give a counterexample to the stated folklore conjecture.

\begin{theorem}\label{thm:main}
For every six-element subset \(S\subseteq\{0,\ldots,11\}\) there is a
specified cycle \(z_S\) in the degree-four cubical chain model of
\(F_{12}(G)\). For every integer vector \(v=(v_S)\),
\[
 \sum_S v_S[z_S]=0\quad\Longleftrightarrow\quad v_S\in 2\Z
 \ \text{for all }S .
\]
In particular \(H_4(F_{12}(G);\Z)\) contains a subgroup isomorphic
to \((\Z/2)^{924}\).
\end{theorem}

A local calculation can show that a class doubles to a boundary, but a
larger source space can still fill the class itself. The decisive step here
is to project an \emph{arbitrary} degree-five preimage onto the two
adjacent-column quotients. The possible extra lower relations come from
a shared kernel. A seam is a pair of rail cuts between adjacent columns.
A cycle on six labels at an end vanishes under a map that forgets the
rail and order of its seam letters while keeping their label set.
Pairing two such cycles produces
one integral shared direction for each ordered allocation \(S,S^c\).
The lower image of each direction has detector value \(2\), whereas the
proposed degree-four class has detector value \(1\). The same construction
provides a signed integral filling of twice each class.

Section \ref{sec:cubes} identifies the geometric chain groups and signs.
Section \ref{sec:reduction} reduces an arbitrary preimage and identifies
the shared kernel. Section \ref{sec:cert} explains the finite end and
adjacent certificates. Section \ref{sec:finish} combines the parity
obstruction with the actual fillings. The accompanying support includes
an expanded proof and a declaration-by-declaration correspondence.

\section{The cubical chains and their signs}\label{sec:cubes}
Suppress the four bivalent vertices of the ladder to obtain three
columns of two trivalent vertices each. Order the vertices by column
from left to right, top before bottom. At each end, the path through
the original end rung becomes an arc parallel to the rung between
the two retained end vertices. Suppression preserves the graph realization and
induces a homeomorphism on ordered configurations.

A cube specifies a stationary label or an empty state at each inactive
vertex, a distinct moving label and incident half-edge at each active
vertex, and a word of stationary labels on each edge. The two faces of
an active parameter put its mover at the vertex or insert it at the
specified end of the word. All labels are distinct. Two different movers
may use opposite ends of one edge. For example, on an edge with a left
mover \(a\), stationary word \(bc\), and a right mover \(d\), the upper
left face has stationary word \(abc\) and retains the right mover.
The lower left face puts \(a\) at the left vertex and retains \(bc\).
With the left active coordinate first, these faces enter with signs
\(+1,-1\), respectively. This rule includes empty stationary words.

Here is the normalization underlying the cube model. For an edge
with \(m>0\) interior labels use left and right parameters \(l,r\).
The normalized position of label \(j\), counted from zero along that
edge, is
\[
                   \frac{l+j}{l+m-1+r}\qquad (0\le j<m).
\]
At an unoccupied vertex first cap at one the ratio of the first gap to
the next gap on each incident edge. The value for an empty edge is
one. Divide each ratio by the minimum of the other capped ratios and
cap again at one. This leaves at most one parameter below one.
At an occupied endpoint the parameter is one. For \(m=1\), the
uncapped endpoint ratios on the edge are reciprocal, so the two ends
cannot select the same mover. As a mover reaches an endpoint, the
selected parameter tends to zero and the other parameters at the
vertex tend to one. Setting \(l=0\), for instance, gives the normalized
positions of the shorter word with its new left parameter one after
the first label is removed. The same calculation at both ends gives
the shorter word when two different movers arrive simultaneously.
If those are the only two letters, the remaining word is empty.

To pass from normalization to a homotopy, fix the labels already at
vertices and interpolate each interior coordinate from its original
value to its normalized value. The coordinate differences of any
two consecutive labels are positive at both endpoints of the
interpolation, so the entire motion preserves their order. Interior
labels remain on their open edges. For continuity, cover the
configuration space by the finitely many closed layouts specifying
the closed edge or vertex for each label and the weak order on
each edge. At a common face, an endpoint label remains at the
vertex, and the shortening formulas above agree with the layout
that treats it as a vertex label. The ratio limits at occupied
vertices give the same parameters on the incident edges. The chart
maps therefore agree on overlaps and give a continuous homotopy.
Its endpoint normalizes into the union of the realized cubes.
Normalization fixes that union, and the interpolation is constant
on it. This gives a deformation retraction onto the cubical spine.
The original ladder has the same configuration space up to the
homeomorphism from suppression of the bivalent vertices.

The cube interiors are disjoint and the two face operations give
their identifications. The finite gluing gives a CW structure on
the spine. This construction gives the model used here. Earlier
ordered and cubical models are described in \cite{cl,hkw}.
The checked closed layouts, endpoint limits, homotopy and CW
structure are located in \suppref{M1--M2}.

Orient every cube by its active vertices in the fixed global vertex
order. The face with rank \(i\), counted from zero, has sign
\((-1)^i\) at parameter one and its negative at parameter zero.
To compare with the actual cellular boundary, take the relative
connecting map for three consecutive skeleta and project to the
chosen target cell. If the target is nonincident, the characteristic
map lands in the complement of the target open cell and the coefficient
vanishes. For an incident facet, the source triple is the cube, its
boundary, and the union of the other facets. Relative excision at the
source and target identifies its coefficient with that of the
standard cube and its chosen facet. The facet chart inserts the
deleted coordinate and keeps the order of the remaining coordinates.
The relative connecting isomorphism for this triple gives a unit
reference coefficient. Reflecting the selected coordinate reverses
the source relative class and exchanges its endpoints. An adjacent
coordinate transposition also reverses that class and moves the
selected facet one position. Naturality gives the reference unit
times the alternating endpoint sign for every incident coefficient.
The unit is common to each differential. Reorient degrees three
and five by the respective units to identify both maps with their
cubical matrices in the \emph{same} degree-four basis. These facts are
proved using the actual relative maps in \suppref{M2}. Cellular
homology of the spine then computes the stated integral singular
homology \cite[\S2.2]{hatcher}.

\section{The full degree-five image}\label{sec:reduction}
\subsection{The three-column reduction}
At a vertex retain the empty state and differences of moves against
one reference half-edge. In the quotient by these differences and the
empty state, the reference move pairs by a signed unit with the
matching occupied vertex. Filtering by the moves at the other vertices
eliminates these pairs. The reduced differential inserts a mover
along its half-edge minus insertion along the reference half-edge.
This agrees with the word convention in \cite[Construction 3.11]{hkw}.
On each cut the two rails carry ordered words. Balancing identifies
all splits of a completed rail word. Opposite-end insertions commute,
and the tensor signs follow the order left, middle, right. Integral
local contractions preserving the far-end seam actions give the
transferred column model. For example, the end contraction fixes the
two internal words and contracts the incidence graph of the two marks.
Two internal words of length at least two leave a signed four-cycle.
The remaining boundary lowers internal count, so the perturbation
series terminates. The checked ordinary comparison reflects
arbitrary ordinary boundaries into the legal reduced presentation,
including all four middle-square types \suppref{M3}.

Write \(X_i=C_{2,i}\), \(K_i=\ker d_{1,i}\),
\(U_i=\operatorname{im}d_{2,i}\), \(Z_i=\ker d_{2,i}\),
and \(H_i=K_i/U_i\), with \(i=L,M,R\).
Juxtaposition denotes balancing over the intervening seam words,
always in distinct-label degrees. Each column has primitive
local \(d_1\) and \(d_2\) images. The \(d_1\) assertion is incidence.
For \(d_2\) a local cut into stars reduces to the two one-sided
incidence images. Their diagonal quotient is free by the top
two-cut comparison. The following lemma explains which inclusions survive balancing.

\begin{lemma}\label{lem:seam-exact}
Let \(E\) be the word algebra on the two seam rails, graded by
label multiplicity, and use only nonnegative grades. If \(N\) is free
abelian in each degree with distinct labels, then in those degrees
\(\operatorname{Tor}^E_j(N,W)=0\) for \(j>2\) and every opposite
graded module \(W\). The same holds with the sides reversed.
If \(0\to Y\to F_1\to F_0\to N\to0\) is exact in these degrees
and the \(F_i\) are free over the seam in these degrees, then
balancing with \(Y\) preserves short exact sequences in
distinct-label degrees.
\end{lemma}

\begin{proof}
The diagonal resolution of \(E\) uses the path of cuts of each
completed rail word. For two rails its degree-zero generators are
pairs of cuts. Its degree-one generators move one cut across one
letter, and its degree-two generators move one cut on each rail.
On a fixed pair of words this is the augmented cellular chain
complex of a product of two paths. In the bimodule, the letters
outside the moving cuts give the two free word actions. The
augmented complex splits on either underlying module side by
exactness and freeness of the bimodule terms and of \(E\) on
that side. Tensor on the \(N\) side. The complex stays exact,
and the terms on the other side are free in distinct-label
degrees because the coefficient groups of \(N\) there are
free abelian. A repeated-label degree cannot contribute to a
distinct-label degree since all degrees add nonnegative label
multiplicities. Equivalently, the submodule in repeated degrees
has a graded free resolution generated in repeated degrees.
This proves the length bound on Tor in the stated degrees.
The two short exact sequences from \(F_1\to F_0\) then give
\(\operatorname{Tor}^E_1(Y,W)\cong\operatorname{Tor}^E_3(N,W)=0\)
there. The long exact sequence for Tor gives the asserted
preservation of injections, and tensoring is right exact.
\end{proof}

For \(K_i\) and \(Z_i\) use the original cokernels of \(d_{1,i}\)
and \(d_{2,i}\), respectively. Local primitivity gives their
abelian freeness on each distinct label set. The two free terms
are \(C_{1,i},C_{0,i}\) and \(C_{2,i},C_{1,i}\), respectively.
Thus the needed tensor inclusions follow with the other seam
action retained. The detailed cut calculation and the
formal checks of the particular inclusions used below are
located in \suppref{M3--M5}.

\subsection{Reducing an arbitrary preimage}
A degree-five preimage has components \(a,b,c\) of degrees
\((1,2,2),(2,1,2),(2,2,1)\). The classes of interest have only the
two lower mixed coordinates \(P,T\). The mixed degrees of
\(P,Q,T\) are \((1,1,2),(1,2,1),(2,1,1)\), respectively.
Thus the three pure equations hold and \(Q=0\), with signs
\begin{equation}\label{eq:three}
 P=-d_Ma+d_Lb,\qquad
 Q=-d_Ra+d_Lc,\qquad
 T=-d_Rb+d_Mc.
\end{equation}
The pure equations impose \(d_La=d_Mb=d_Rc=0\).
In \(Q=0\) the two end images intersect in \(U_LX_MU_R\).
Indeed a free middle-square generator separates the two end
tensors, and their primitive inclusions split over \(\Z\) on
each assigned label set. Lift the common value to \(X_LX_MX_R\)
and subtract its \(D_6\) boundary. This leaves the \(D_5\)
image unchanged and makes \(d_Ra=d_Lc=0\) separately.

Project \(P\) by \(d_R\) and \(T\) by \(d_L\). The common
term \(v=d_Ld_Rb\) lies in \(V=U_LK_MU_R\), and the
pair of outputs is
\[
 \Delta(v)=(i_Lv,-i_Rv)
        \in K_LK_MU_R\oplus U_LK_MK_R .
\]
Here \(i_L,i_R\) are induced by the corresponding inclusions
\(U_i\hookrightarrow K_i\). In the lower target
\(K_LK_MZ_R\oplus Z_LK_MK_R\), the right differential on \(P\)
and the left differential on \(T\) vanish because \(Z_R,Z_L\)
are top kernels. These projections land in the groups displayed
above. Their inclusions into \(K_LK_MC_{1,R}\) and
\(C_{1,L}K_MK_R\) are injective. For example, tensoring
\(U_R\hookrightarrow C_{1,R}\) with \(K_LK_M\) is exact by
the two successive squarefree tensor exactness statements of
\S3.1. The reflected argument gives the other inclusion.
Consequently \(i_Lv=i_Rv=0\) and \(v\in\ker\Delta\).
The map \(b\mapsto v\) is onto.
Its kernel consists of sums in which one end square is replaced
by an end cycle. These sources and the corrected \(a,c\) give
the two ordinary lower boundary sums
\(U_LK_MZ_R+K_LU_MZ_R\) and \(Z_LK_MU_R+Z_LU_MK_R\).
Their quotient is
\[
              \mathcal R=H_LH_MZ_R\oplus Z_LH_MH_R.
\]
Consequently a full boundary in this lower target is an ordinary
lower boundary plus a lower correction from a lift of
\(\ker\Delta\). The proof starts from every ordinary preimage, so
this statement includes preimages whose pure or projected terms
cancel. The converse follows by lifting and adding the specified
ordinary lower sources. The expanded proof and the checked legal
projection are in \suppref{M4}.

\subsection{The shared kernel and its integral lift}
Pooling takes the middle degree-zero homology. For each fixed label
set this is one free coordinate. Seam moves vary either split, and a
rung singleton moves a label to the other rail and back at a chosen
split. These moves gather the labels onto one rail and generate all
orders there. Thus each of the four seam actions adds the chosen
label to the same pooled coordinate.

Resolve each end image \(U_i\) by \(Z_i\to X_i\) in resolution
degrees one and zero. Apply the balanced total of these two end
resolutions to the middle incidence sequences
\[
 0\to K_M\to C_{1,M}\to J_M\to0,\qquad
 0\to J_M\to C_{0,M}\to \mathsf P\to0 ,
\]
where \(J_M=\operatorname{im}d_{1,M}\) and \(\mathsf P\) is the
pooled module. The free end terms give short exact sequences of
complexes. The free middle terms have vanishing positive
resolution homology. Two connecting maps therefore identify the top
pooled kernel with the kernel of \(V\to U_LC_{1,M}U_R\).
Replacing either end resolution by \(K_i\) in degree zero leaves
a length-one resolution. This and the free middle degree-one
inclusion identify that kernel with \(\ker\Delta\).
These are integral maps with the original signed projections
\suppref{M5}.

For an explicit lift, write end cycles with zero pooled value as
\(f_L=\sum_i x_i a_i\) and \(f_R=\sum_j b_j y_j\), in free end-square
generators \(x_i,y_j\). The word coefficients \(a_i,b_j\) vanish under
pooling. With \(m_0\) the empty middle state, choose middle incidence
fills \(d_Mh_i=a_i m_0\) and \(d_Mk_j=m_0 b_j\). The first end-resolution
differential of \(f_Lm_0f_R\) lifts to
\[
       \sum_i x_i h_i f_R-\sum_j f_L k_j y_j .
\]
The second gives \(\sum_{i,j} x_i(h_i b_j-a_i k_j)y_j\).
Each middle parenthesis is a cycle because its two incidence
boundaries agree. Projection of the outer squares to \(U_L,U_R\)
gives the shared direction. The minus sign in the first lift
comes from left \emph{resolution} degree one. The signs in
\eqref{eq:three} come from the physical chain degrees. The two
connecting maps introduce no scalar.

\section{The finite integral input}\label{sec:cert}
\subsection{The end certificates}
A transferred end-square word has two internal words of lengths
at least two and two seam words. The prefix consists of internal
count less than the total label count. At six labels a prefix
source is an order of all six labels and a placement
\((a,c,t)\). Cut the first internal word after \(a\) letters, the
second after \(c\) in the whole order, and the first seam word
after \(t\) of the remaining letters. The two lengths are
\(a,c-a\). For \(c=4\) there are three placements. For \(c=5\)
there are two internal splits and two seam splits for each.
The checked domain is \(6!\cdot7=5040\) source entries.

For the actual prefix boundary columns \(b_j\), the certificate
checks integral expressions in 2819 pivots \(p_i\). For each \(p_i\)
a designated column has coefficient \(\pm1\) on \(p_i\) and only
earlier pivots otherwise. Induction puts each pivot in the image.
The normalized pivot is \(+1\) on its assigned row and later
pivots vanish there. Thus reduction clears the pivot rows over
\(\Z\) and has kernel exactly the image. Its residual rows lie in
a free group, which proves saturation. For example, subtracting
three copies of a pivot clears a coefficient \(3\) and later
pivots leave that coordinate zero.

For spanning the cycle kernel, each source is also expressed
as a combination of padding rows and lifts \(g_i\) of the
boundary pivots. The checker verifies the unit equations
implying \(d g_i=p_i\) and checks the 2220 seam-supported seeds
and the specified fixture. The graph projection subtracts the
lift of a boundary. It kills the \(g_i\) and fixes cycles, so
every prefix cycle is a padding combination plus an integral
multiple of the fixture. A separate unit readout gives
independence and the fixture has zero pooled value.
The smaller end cases and the six-label certificate yield a
split pooled map through six labels. The basis change uses the
primitive leading unparked coordinates, with corrections at
strictly smaller internal count, so it is integral triangular
in the pooled word modules. Hence there is no pooled kernel
below six labels and there is one fixture generator on each
six-set in degree six \suppref{M5--M6}.

In total degree twelve first impose the right pooled kernel
condition. The right factor uses at least six labels, so the
left split calculation through six applies even when the
right factor uses more than six. The only joint kernel terms
have exactly six labels at each end, with their two fixture
generators. The two distinguished ends give all
\(\binom{12}{6}=924\) ordered allocations.

\subsection{The adjacent certificates}
The finite adjacent calculation starts with a fixed six-label
preimage and twice a correction in the pure components. Both
are given as signed integral sums of legal word keys. The checker identifies
their raw-chain columns before summing coefficients. In the
center projection their boundary is the specified fixture.
In the four pure square-end projections the boundary is zero.
After relabelling and adjoining the opposite end cycles, let
\(b_L,b_R\) be the middle-one portions of the adjacent fills and
let \(a_k^{\rm raw},c_k^{\rm raw}\) be the left and reflected
right square pieces before spectator insertion. Write \(I_R,I_L\)
for insertion of the right and left spectator cycles. The physical
square sources are \(a_k=I_R a_k^{\rm raw}\) and
\(c_k=-I_L c_k^{\rm raw}\). This sign on the right square pieces
is part of the conversion to the full source. The mixed square
contributions are therefore \(A_P=-\sum_k d_M I_R a_k^{\rm raw}\)
and \(A_T=-\sum_k d_M I_L c_k^{\rm raw}\), with the middle
differential of each of the four square types. The checked mixed
identities in the common target coordinates are
\[
 d_L b_L+A_P=-2h_L=2p,\qquad
 d_R b_R+A_T= 2h_R=2t .
\]
Here \(d_L,d_R\) are the raw local top differentials.
The Koszul minus sign in \(T\) in \eqref{eq:three} is applied
when assembling the full source. The signed halves are \(p=-h_L\)
and \(t=h_R\), using the decoded raw and reflected half, respectively.
The right transport reverses the seam words.
Interchanging local degrees \(1,2\) gives sign \(+1\) on the
source, and interchanging degrees \(1,1\) gives sign \(-1\)
on the half \suppref{M7}.

The sparse certificate partitions the signed contributions
into bins of row coordinates, verifies the decoded contributions
and their coverage, and checks the exact integer sums.
A detector on the left adjacent quotient kills the ordinary lower
relations and evaluates to one on the chosen half. It evaluates
to twice that on the corresponding lower correction. The detector
on the twelve-label family selects the complementary right
fixture coordinate before reading that adjacent quotient.
Relabelling preserves the equations and the relevant seam actions.
The detector of an allocation has zero value on the half for
each other allocation. The support locates the typed detector
and doubling identities, including the two orientation conventions
\suppref{M7--M8}.

\section{The relations and the singular classes}\label{sec:finish}
For allocation \(S,S^c\), the ordinary representative \(z_S\)
is the sum of the ordinary-chain inclusions of \(p,t\).
Appendix \ref{app:certificate-bridge} specifies the two halves
and the inclusions from the exact finite data. In the common
middle-one source use \(b=b_L-b_R\), with the opposite end
cycles included in the end-square groups. The two center terms
cancel. The right spectator gives \(d_Rb_L=0\), and the left
spectator gives \(d_Lb_R=0\). The square parts contribute
\(A_P,A_T\) in the mixed positions. Their pure equations and
the spectator cycle equations give zero in the pure and \(Q\)
components. The two remaining components are
\[
 P=A_P+d_L(b_L-b_R)=2p,\qquad
 T=A_T-d_R(b_L-b_R)=2t .
\]
The subtraction of \(b_R\) cancels the sign of its right
differential. The right square sign is already included in \(A_T\). This gives \(w_S\) with \(D_5w_S=2z_S\)
\suppref{M7--M8}. Since \(D_4D_5=0\)
and the degree-three chain group is free, \(D_4z_S=0\).
Linearity now fills all even integer combinations.

Conversely, let \(\sum_S v_Sz_S\) be an ordinary boundary.
The full-image reduction expresses its lower terms as ordinary
lower boundaries plus the corrections from some integral vector
in the shared basis. The detector for \(S\) kills those ordinary
lower terms, reads an even number on the corrections, and reads
\(v_S\) on the input combination. Thus every \(v_S\) is even.
This uses each detector on the \emph{whole} allowed image, with
no constraint on a hypothetical filling beyond being a boundary.

The signed comparison keeps the degree-four basis fixed.
Projection of any ordinary filling onto degree five gives the
same homogeneous boundary. It follows that the even coefficient
condition transfers in both directions through the cellular
comparison to singular homology. The checked indexing list is
complete and duplicate-free, and its size is 924. The two closed
formal declarations identify the actual cycle class of every
integral coefficient vector and its kernel \suppref{M8--M9}.
This proves Theorem \ref{thm:main}.

\section{Scope, further extensions, and assurance}
\paragraph{Scope and further directions.}
The theorem identifies the subgroup generated by these specific
cycles. The full torsion subgroup, behavior at eleven labels, and
extension to longer ladders remain separate questions.

\paragraph{Research standard, status and verification.}
This edition applies the author's published research and
verification protocol, the AI Assisted Mathematical Research Public
Release Standard (AIM-R), version 2.6, editorial edition 2 \cite{aimr}.
The theorem and its subgroup consequence are presented provisionally
in this edition. The mechanical route checks the actual chain
comparison, finite certificates and the two closed statements in
Lean 4.34.1, with pinned Mathlib and the pinned Hatcher formalization
\cite{formalhatcher}. The terminal reports list propositional
extensionality, classical choice and quotient soundness as the
axioms. The reports list zero dependencies on axioms introduced by
compiled evaluation. The Verification and
Reproducibility Report records the correspondence and the trust base.

\paragraph{AI assistance and actual human assessment.}
Robert Barritz directed the research target and scope, authorized
the bounded checks, and retains responsibility for release and
corrections. OpenAI Codex assisted with mathematical exploration,
certificate construction, formal verification and exposition.
A fresh-context Codex agent checked readability and traced the
claims of an earlier manuscript to their proofs using its linked support.
The agent checked the resulting corrections against the Lean source.
Claude (Anthropic) and ChatGPT (OpenAI) provided adversarial AI
reviews of the earlier preprint and its support. Claude reports a
partial independent Lean rebuild. ChatGPT independently checked
the local integer calculations. The report gives their scopes.
No qualified human mathematical examination is recorded.

\paragraph{Tools and computational resources.}
Python generated exact integer certificate data. Lean checks their
typed equations, coverage and assembly. The clean replay rebuilt
the project and Hatcher closure from source with pinned precompiled
standard library and package inputs. The full replay took several
hours on the recorded Windows host and resumed from verified
objects. The support describes both the quick evidence check and
the complete source replay.

\paragraph{Reproducibility and supporting material.}
\hypertarget{support}{}The companion file
\nolinkurl{Twelve_Label_Support_V1.zip} accompanies Version 1.
Open that archive and start at \nolinkurl{README.md}. Find the Verification and
Reproducibility Report at \nolinkurl{report/VERIFICATION_AND_REPRODUCIBILITY.md}.
Its claim-to-proof map uses identifiers M1--M9 for the
load-bearing components. The support includes the exact proof
sources, replay instructions and clean-build evidence.

\paragraph{Reuse and declarations.}
Original text, code and data are offered under
\href{https://creativecommons.org/publicdomain/zero/1.0/}{CC0 1.0 Universal}.
Third-party materials retain their applicable rights.

\paragraph{Corrections.}
Please identify the version and affected statement in reports
submitted at \url{https://tally.so/r/XxVr7O}. Released editions
will be preserved and substantive corrections linked to the
versions they affect.

\appendix
\section{Exact representatives and the formal statement}
\label{app:certificate-bridge}

\paragraph{Ordinary chain basis.}
After suppressing the four bivalent vertices, a cell is a tuple
\((s,w)\). Its six vertex slots \(s(v)\) are empty, occupied by
a label \(a\), or moving with label \(a\) and a chosen incident
half-edge. Its nine words \(w(e)\) list the stationary interior
labels in edge order. In \texttt{Ordinary n} the labels in the
nonempty slots and words together form a permutation of
\(0,\ldots,n-1\). The degree counts the moving slots.
For a moving slot \(v\), let \(s_v^1\) be the face that empties
the slot and inserts its label at the incident end of the word.
Let \(s_v^0\) be the face that occupies the vertex with the label.
The column contribution at \(v\) is
\[
 \mathrm{dCol}(v,s)=(-1)^{\#\{u<v:\ u\text{ moving}\}}
                      \bigl([s_v^1]-[s_v^0]\bigr),
\]
and it is zero at a stationary or empty slot. Sum these
contributions to get the ordinary cubical boundary. These
definitions correspond to \texttt{CubicalStates.Cell},
\texttt{CubicalStates.Ordinary} and \texttt{CubicalBoundary.dCol}.

\paragraph{From the finite lists to \(z_S\).}
Use the six-label end cycle selected by the end split on each
six-set. It is the chosen pooled-zero fixture, with its original
coefficients, transported by the increasing bijection from the
standard six labels. The literal is \texttt{SixLabelLiteral.data}, whose evaluation is identified by \texttt{actual\_fixture\_read}. The reflected end uses the corresponding
transport on the other side. The exact input and its normalization
are located in \texttt{EndReplayInputs.inputs} and
\texttt{ResidualWeightedSlots.raw}.

The mixed-half list consists of finite pairs of word keys and
integer coefficients. Decode its two internal words, the middle
word and four seam words. The half has one middle mark, which
specifies the active middle slot, its label and its direction. Embed these terms into the
raw word rows, sum coefficients of equal keys and discard zero
coefficients. This is \texttt{RawAdjacentFinite.half}, from the
literal \texttt{SignedLiteral.mixedHalf}. The right list
\texttt{reflectedHalf} applies the signed reflection term by term
before collecting equal keys. Relabel the left list on \(S\)
and the right list on \(S^c\). Take the negative left list with
the right fixture as spectator and the reflected right list with
the left fixture as spectator. These are \(p,t\), as defined by
\texttt{CanonicalRawHalf.exactLeftHalf} and
\texttt{AdjacentFillCalibration.rightHalf}.

To express the result in the ordinary basis, include each mixed
coordinate into its raw triple, pack the raw words, recover the
reduced cell and expand the reference-move differences. Add the
two resulting ordinary chains. The function \texttt{mixed} in
namespace \nolinkurl{CubicalCycleTransport} implements this procedure
in \texttt{ReplayAll.lean}. The definition \texttt{cycle} in
\nolinkurl{VerifiedTwelveLabelCycles} uses it in
\nolinkurl{TwelveLabelCyclesReplay.lean}. The linked report gives
the exact finite lists, decoders and verification points
\suppref{M6--M9}.

\paragraph{What the terminal check proves.}
In Lean, \texttt{integralH4} (printed with a subscript \(4\) in
the source) is the value of the degree-four singular homology
functor with coefficient object the additive group of literal
integers, evaluated at the original ordered configuration space.
The checked \texttt{integralClass} sends \(v\) to the class of
the above ordinary-chain family through the signed comparison.
Under the checked bijection from \(\mathrm{Fin}(924)\) to the
six-subsets, the terminal statement is
\[
 \forall v:\mathrm{Fin}(924)\to\mathbb Z,\qquad
 \operatorname{integralClass}(v)=0
 \ \Longleftrightarrow\
 \exists u:\mathrm{Fin}(924)\to\mathbb Z,\ v=u+u .
\]
The companion statement constructs an injective additive map
on \(\mathrm{Fin}(924)\to\mathbb Z/2\) and identifies its value
on every reduced integer vector with \(\operatorname{integralClass}(v)\).
Both declarations are closed. The linked Lean file gives their
literal statements, under \texttt{ClosedTwelveLabelSingular},
and the report gives the checked route and trust base \suppref{M9}.


\begingroup\small
\begin{thebibliography}{9}
\setlength{\itemsep}{0pt}\setlength{\parsep}{0pt}
\bibitem{an}
B.~H. An, \emph{Torsion of every finite order in the homology of graph
braid groups}, preprint, 2026.
\href{https://arxiv.org/abs/2610.04305v1}{arXiv:2610.04305v1}.
\bibitem{aimr}
R.~Barritz, \emph{AI Assisted Mathematical Research Public Release
Standard}, v2.6, editorial edition 2, 31 October 2026.
\href{https://doi.org/10.5281/zenodo.23844700}{doi:10.5281/zenodo.23844700}.
\bibitem{cl}
S.~Chettih and D.~Lütgehetmann, The homology of configuration spaces
of trees with loops, \emph{Algebr. Geom. Topol.} 18 (2018), 2443--2469.
\href{https://msp.org/agt/2018/18-4/agt-v18-n4-p13-s.pdf}{doi:10.2140/agt.2018.18.2443}.
\bibitem{hkw}
L.~Hainaut, B.~Knudsen and N.~Wawrykow, \emph{Representation asymptotics
in the homology of pure graph braid groups}, preprint, 2025.
\href{https://arxiv.org/abs/2510.00201v1}{arXiv:2510.00201v1}.
\bibitem{hatcher}
A.~Hatcher, \emph{Algebraic Topology}, Cambridge University Press, 2002.
\href{https://pi.math.cornell.edu/~hatcher/AT/AT.pdf}{Author's electronic edition}.
\bibitem{formalhatcher}
\emph{Algebraic Topology (Hatcher)}, the Lean development in
\texttt{Deicyde/hatcher-at}. \href{https://github.com/Deicyde/hatcher-at/tree/b0f25ecf42107591877064155771c932f91f964d}{Pinned source at commit \texttt{b0f25ecf42107591877064155771c932f91f964d}}.
\end{thebibliography}
\endgroup
\end{document}